\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Majority votes of threshold gates computing the parity of the number of inversions need size 2\textasciicircum((1/2-o(1))n)},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\INV}{\mathrm{INV}}

\title{Majority votes of threshold gates computing the parity\\ of the number of inversions need size $2^{(1/2-o(1))n}$}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $\INV$ read $d$ numbers of $b=\lceil\log_2d\rceil$ bits each ($n=db$ input bits) and output the parity of their number of inversions. Every majority vote of threshold gates with arbitrary real weights that computes $\INV$ has size at least $2^{(1/2-o(1))n}$. This follows from a bound for the sign of $\sigma\in S_d$ given by its permutation matrix: for $d\ge2$, a top gate with integer weights over such gates that computes it has total weight at least $d!/(2d^{(d+5)/2})$, which for a majority vote is the number of gates. The tool is a correlation bound: in each set $\{\sigma\in S_d:\sum_jW_{j\sigma(j)}\ge\theta\}$ ($W\in\mathbb{R}^{d\times d}$, $\theta\in\mathbb{R}$), the numbers of even and odd permutations differ by at most $d^{(d+5)/2}$, because $\sum_\sigma\sgn(\sigma)e^{i\sum_jW_{j\sigma(j)}}=\det[e^{iW_{jk}}]$, which Hadamard's inequality bounds by $d^{d/2}$. A second application: for $d\ge4$, $r\ge1$, a circuit computing the sign with an arbitrary top function and bottom weight vectors in at most $r$ directions needs at least $d^{(1-2/\ln{d})d/(2r)-5}-1$ bottom gates.
\end{abstract}

\section{Introduction}

For $\sigma\in S_d$ let $P_\sigma\in\{0,1\}^{d\times d}$ be its permutation matrix, $(P_\sigma)_{jk}=1$ exactly when $\sigma(j)=k$, and let $\sgn(\sigma)=(-1)^{\mathrm{inv}(\sigma)}$, where $\mathrm{inv}(\sigma)$ is the number of pairs $j<k$ with $\sigma(j)>\sigma(k)$. The \emph{sign function} receives the $d^2$ entries of $P_\sigma$ and outputs $1$ when $\sigma$ is odd and $0$ when $\sigma$ is even. It is a partial function on $\{0,1\}^{d\times d}$, and every lower bound below holds for every total extension. Dafni, Filmus, Lifshitz, Lindzey and Vinyals~\cite[Sect.~9]{DFLLV} ask what the complexity of computing the sign of a permutation is. They note that the sign is analogous to parity, that counting inversions gives a circuit of size $O(d^2)$ over AND, OR and NOT gates of unbounded fan-in on this encoding and a formula of size $O(d^5\log d)$ with gates of bounded fan-in, and that the best formula lower bound they could obtain is $\Omega(d^3)$.

We write $[A]$ for $1$ if the statement $A$ holds and $0$ otherwise. A \emph{threshold gate} on $\{0,1\}^N$ computes $[\ip wx\ge\theta]$ with $w\in\R^N$ and $\theta\in\R$; here $\ip wx=\sum_iw_ix_i$, and for $d\times d$ matrices $\ip WX=\sum_{j,k}W_{jk}X_{jk}$, so $\ip W{P_\sigma}=\sum_jW_{j\sigma(j)}$. By a \emph{halfspace of permutations} we mean a set $\{\sigma\in S_d:\ip W{P_\sigma}\ge\theta\}$ with $W\in\R^{d\times d}$ and $\theta\in\R$, that is, the set $\{\sigma:g(P_\sigma)=1\}$ for a threshold gate $g$ on $\{0,1\}^{d\times d}$. A \emph{majority vote} of $s$ threshold gates $g_1,\dots,g_s$ outputs $[\sum_{\ell=1}^sg_\ell(x)\ge\tau]$ for a real $\tau$; the gates need not be distinct, so a majority vote is the same as a top threshold gate with positive integer weights, and the threshold $\tau$ is arbitrary. A \emph{depth-two threshold circuit} consists of threshold gates $g_1,\dots,g_s$ on the input (the \emph{bottom gates}) and one threshold gate applied to $(g_1(x),\dots,g_s(x))$ (the \emph{top gate}); its \emph{size} is $s$. A majority vote is the case where all top weights equal $1$. A threshold circuit of depth three has one more layer of threshold gates between the bottom gates and the top gate.

For majority votes of threshold gates, exponential lower bounds are known for the inner product modulo $2$ of two $m$-bit strings, a function of $N=2m$ input bits, while for depth-two threshold circuits with arbitrary weights in both layers the lower bounds cited below are polynomial. Hajnal, Maass, Pudl\'ak, Szegedy and Tur\'an~\cite[Thm.~3.6]{HMPST} proved that for every $\varepsilon>0$ and every polynomial $p$, depth-two threshold circuits computing the inner product with arbitrary weights at the bottom and integer top weights of absolute value at most $p(m)$ have size at least $2^{(1/3-\varepsilon)m}=2^{(1/6-\varepsilon/2)N}$ for all sufficiently large $m$, and Nisan~\cite[Thm.~4]{Nis94} proved that every majority vote of threshold gates computing it has size $2^{\Omega(m)}=2^{\Omega(N)}$. Theorem~\ref{thm:main} below is the analog for the sign of a permutation. The sign has polynomial-size threshold circuits of depth three: the gates $y_{jk}=[\sum_hh\,x_{jh}-\sum_hh\,x_{kh}\ge1]$ for $j<k$ compute $[\sigma(j)>\sigma(k)]$ on $x=P_\sigma$, the gates $z_t=[\sum_{j<k}y_{jk}\ge t]$ for $t=1,\dots,\binom d2$ compute $[\mathrm{inv}(\sigma)\ge t]$, and the top gate $[\sum_t(-1)^{t+1}z_t\ge1]$ outputs the parity of $\mathrm{inv}(\sigma)$; this uses $d(d-1)+1$ gates with integer weights of absolute value at most $d$. For depth-two threshold circuits with arbitrary weights in both layers, Kane and Williams~\cite{KW16} proved that a function of $n$ input bits computable in linear time needs $\Omega(n^{3/2}/\log^3n)$ gates, and Chen, Tal and Wang~\cite{CTW26} that a function in $\mathsf E^{\mathsf{NP}}$ (the decision problems solvable in time $2^{O(n)}$ by a deterministic machine with an oracle for an NP-complete problem) needs size $n^{2.5-\varepsilon}$ for every $\varepsilon>0$.

\begin{theorem}\label{thm:main}
Let $d\ge2$. Let $g_1,\dots,g_s$ be threshold gates on $\{0,1\}^{d\times d}$ with arbitrary real weights, let $v_1,\dots,v_s$ be integers and $\tau$ a real number, and suppose that for every $\sigma\in S_d$
\[
\Big[\sum_{\ell=1}^sv_\ell\,g_\ell(P_\sigma)\ge\tau\Big]=1\quad\text{exactly when $\sigma$ is odd.}
\]
Then $\sum_{\ell=1}^s|v_\ell|\ge d!/(2d^{(d+5)/2})$. In particular, every majority vote of $s$ threshold gates with arbitrary real weights that computes the sign of a permutation in $S_d$ from its permutation matrix has
\[
s\;\ge\;\frac{d!}{2\,d^{(d+5)/2}}\;=\;2^{(1/2-o(1))\,d\log_2d}\;=\;2^{(1/4-o(1))\sqrt{n'}\,\log_2n'}\qquad(d\to\infty;\ n'=d^2\text{ input bits}).
\]
\end{theorem}

\paragraph{Scope.} The inequality holds for every $d\ge2$. Its right side is below $1$ for $d\le14$, exceeds $1$ for every $d\ge15$ (it is increasing from $d=6$ on, and equals $15!/(2\cdot15^{10})>1.13$ at $d=15$), and at $d=100$ it is $100!/(2\cdot10^{105})>4.6\cdot10^{52}$. The bound concerns the total weight $\sum_\ell|v_\ell|$ of a top gate with integer weights; for a majority vote this is the number of bottom gates counted with repetition, and if every $|v_\ell|\le V$ it gives $s\ge d!/(2Vd^{(d+5)/2})$, which is super-polynomial in $d$ when $V$ is polynomial in $d$. For a top gate with arbitrary real weights, the theorem bounds only $\sum_\ell|v_\ell|$ for integer weights $v_\ell$ and an integer threshold that compute the same function of $(g_1(x),\dots,g_s(x))\in\{0,1\}^s$ (such integers exist with $|v_\ell|\le(s+1)^{(s+1)/2}$, by Lemma~\ref{lem:int} with $N=s$), and it does not give a super-polynomial lower bound on the size of depth-two threshold circuits with arbitrary weights in both layers; we do not know whether the sign of a permutation has such circuits of polynomial size.

Theorem~\ref{thm:main} transfers to a total function on the Boolean cube. For $d\ge2$ and $b\ge\lceil\log_2d\rceil$ let $\INV_{d,b}:\{0,1\}^{db}\to\{0,1\}$ read $d$ numbers $u_1,\dots,u_d\in\{0,\dots,2^b-1\}$, each given by its $b$ binary digits in a fixed order, and output the parity of the number of pairs $j<k$ with $u_j>u_k$. For an integer $y\ge0$ and $0\le p\le b-1$, $\mathrm{bit}_p(y)\in\{0,1\}$ denotes the coefficient of $2^p$ in the binary expansion of $y$. For example, for $d=4$ and $b=2$ the permutation $\sigma$ with $\sigma(1),\dots,\sigma(4)=2,4,1,3$ is encoded as $u=(\sigma(k)-1)_k=(1,3,0,2)$, that is, by the bits $01\,11\,00\,10$ (most significant bit first); its inversions are the pairs $(1,3)$, $(2,3)$ and $(2,4)$, so $\INV_{4,2}$ outputs $1$ on this input and $\sigma$ is odd.

\begin{corollary}\label{cor:total}
Let $d\ge2$ and $b\ge\lceil\log_2d\rceil$. If threshold gates $g_1,\dots,g_s$ on $\{0,1\}^{db}$ with arbitrary real weights, integers $v_1,\dots,v_s$ and a real $\tau$ satisfy $[\sum_\ell v_\ell g_\ell(x)\ge\tau]=\INV_{d,b}(x)$ for every $x\in\{0,1\}^{db}$, then $\sum_\ell|v_\ell|\ge d!/(2d^{(d+5)/2})$. For $b=\lceil\log_2d\rceil$ and $n=d\lceil\log_2d\rceil$ input bits, every majority vote of threshold gates computing $\INV_{d,b}$ therefore has size at least $2^{(1/2-o(1))n}$ as $d\to\infty$.
\end{corollary}

The $o(1)$ here tends to $0$ slowly: $\log_2(d!/(2d^{(d+5)/2}))$ lies between $0.35n$ and $0.36n$ at $d=2^{10}$, and between $0.42n$ and $0.43n$ at $d=2^{20}$. The function $\INV_{d,b}$ has threshold circuits of depth three with $d(d-1)+1$ gates, as above, with comparison gates of weights at most $2^{b-1}$.

\paragraph{The idea.} The discriminator lemma of Hajnal et al.\ (Lemma~\ref{lem:disc} below) reduces Theorem~\ref{thm:main} to one halfspace $H$ in the entries of $P_\sigma$: it suffices that the numbers of even and odd permutations in $H$ differ by at most $d^{(d+5)/2}$. After the weights of $H$ are made integers, the values of its linear form $\ip U{P_\sigma}$ lie in a set of $M$ consecutive integers, and the indicator of $H$ is a Fourier series over $\Z_M$ in $\ip U{P_\sigma}$ whose coefficients have absolute values summing to at most $2+\ln M$ (Lemma~\ref{lem:fourier}). This turns the difference into a combination of sums $\sum_\sigma\sgn(\sigma)\,\omega^{\ip A{P_\sigma}}$; each such sum is the determinant $\det[\omega^{A_{jk}}]$ by the Leibniz formula, and Hadamard's inequality bounds it by $d^{d/2}$, far below $|S_d|=d!$ as $d\to\infty$ (the ratio $d^{d/2}/d!$ tends to $0$; at $d=2$ both equal $2$).

To our knowledge, Lemma~\ref{lem:H}(b), Theorem~\ref{thm:main}, Corollary~\ref{cor:total} and Theorem~\ref{thm:dir} are new. The identity in Lemma~\ref{lem:H}(a) is the Leibniz formula and the inequality is Hadamard's. The reduction to one gate is the discriminator lemma of Hajnal, Maass, Pudl\'ak, Szegedy and Tur\'an~\cite[Lemma~3.3]{HMPST}, which Goldmann, H\aa stad and Razborov restate for arbitrary distributions~\cite[Lemma~4]{GHR92}; Hajnal et al.\ combine it with Lindsey's lemma for the inner product, and we combine it with Lemma~\ref{lem:H}. The integer-weight bound for threshold functions has been proved many times, one early source being Muroga's book~\cite{Mur71}; we use it in the form of H\aa stad~\cite[Thm.~3.2]{Has94}.

Section~\ref{sec:dir} gives a second application of Lemma~\ref{lem:H}: circuits with bottom threshold gates and an arbitrary top function that compute the sign of a permutation from its permutation matrix, and whose bottom gates have weight vectors in at most $r$ directions, need at least $d^{(1-2/\ln d)d/(2r)-5}-1$ bottom gates, for all integers $d\ge4$ and $r\ge1$ (Theorem~\ref{thm:dir}).

\section{Signed counts of halfspaces}

For $C\subseteq S_d$ we call $\sum_{\sigma\in C}\sgn(\sigma)$ the \emph{signed count} of $C$; it is the number of even permutations in $C$ minus the number of odd ones.

\begin{lemma}\label{lem:H}
\begin{enumerate}[(a)]
\item For every real $d\times d$ matrix $W$,
\[
\sum_{\sigma\in S_d}\sgn(\sigma)\,e^{i\ip{W}{P_\sigma}}=\det\big[e^{iW_{jk}}\big]_{j,k=1}^d,\qquad\text{so}\qquad\Big|\sum_{\sigma\in S_d}\sgn(\sigma)\,e^{i\ip{W}{P_\sigma}}\Big|\le d^{d/2}.
\]
\item Let $U_1,\dots,U_q$ be integer $d\times d$ matrices, $\theta_1,\dots,\theta_q$ real numbers and $M\ge1$ an integer such that all values $\ip{U_t}{P_\sigma}$ ($\sigma\in S_d$, $1\le t\le q$) lie in one set of $M$ consecutive integers. Let $C=\{\sigma\in S_d:\ip{U_t}{P_\sigma}\ge\theta_t\text{ for }t=1,\dots,q\}$. Then
\[
\Big|\sum_{\sigma\in C}\sgn(\sigma)\Big|\;\le\;(2+\ln M)^q\,d^{d/2}.
\]
\end{enumerate}
\end{lemma}

Since the values $\ip U{P_\sigma}$ are integers, $\{\sigma:\ip U{P_\sigma}<\theta\}=\{\sigma:\ip{-U}{P_\sigma}\ge\lfloor-\theta\rfloor+1\}$. So part~(b) also bounds the signed count of a cell of an arrangement of $q$ such halfspaces, provided that the values of the forms used, with $-U_t$ in place of $U_t$ for each complement, all lie in one set of $M$ consecutive integers. This holds, for example, when all values of $U_1,\dots,U_q$ lie in $\{-K,\dots,K\}$ and $M=2K+1$, since this set also contains the values of each $-U_t$.

\paragraph{Example.} Let $d=3$, index rows and columns by $0,1,2$, and let $W_{jk}=(jk\bmod3)$. The values $\ip W{P_\sigma}$ are $2,2,2$ for the three even permutations and $4,1,1$ for the three odd ones ($\sigma=(0,2,1)$, $(1,0,2)$, $(2,1,0)$ in one-line notation). So $\sum_\sigma\sgn(\sigma)t^{\ip W{P_\sigma}}=3t^2-2t-t^4$, which is $\det[t^{W_{jk}}]$ by the Leibniz formula; it vanishes at $t=1$, and at $t=e^{2\pi i/3}$ it has modulus $3^{3/2}=d^{d/2}$, the bound of part~(a) for $W'=(2\pi/3)W$. The halfspace $\{\sigma:\ip W{P_\sigma}\ge2\}$ contains $3$ even permutations and $1$ odd one, so its signed count is $2$ (this is the case $d=3$ of Remark~\ref{rem:sharp}, where it is $T_1$).

\begin{proof}[Proof of part~(a)]
Since $\ip W{P_\sigma}=\sum_{j=1}^dW_{j\sigma(j)}$, the sum is $\sum_\sigma\sgn(\sigma)\prod_je^{iW_{j\sigma(j)}}$, which is the Leibniz formula for $\det[e^{iW_{jk}}]$. Every row of this matrix has $d$ entries of modulus $1$, hence Euclidean norm $\sqrt d$, and Hadamard's inequality $|\det A|\le\prod_j\|A_{j\cdot}\|_2$ gives $d^{d/2}$.
\end{proof}

For part~(b) we use the Fourier expansion on $\Z_M=\Z/M\Z$. Let $\omega=e^{2\pi i/M}$. For $f:\Z_M\to\mathbb C$ put $\hat f(a)=\frac1M\sum_{y\in\Z_M}f(y)\omega^{-ay}$, so that $f(y)=\sum_{a\in\Z_M}\hat f(a)\omega^{ay}$. A \emph{cyclic interval} is a set $\{c,c+1,\dots,c+m-1\}\subseteq\Z_M$ with $0\le m\le M$. For example, $\{3,4,0\}\subseteq\Z_5$ is a cyclic interval ($c=3$, $m=3$); such wrapped intervals arise in the proof of Lemma~\ref{lem:H}(b), where a final segment of a window of $M$ consecutive integers is reduced modulo $M$.

\begin{lemma}\label{lem:fourier}
For every integer $M\ge1$ and every cyclic interval $I\subseteq\Z_M$, the indicator $f=1_I$ satisfies $\sum_{a\in\Z_M}|\hat f(a)|\le2+\ln M$.
\end{lemma}

This is a standard estimate; we prove it for completeness.

\begin{proof}
If $m=0$ then $\hat f=0$; if $m=M$ then $\hat f(0)=1$ and $\hat f(a)=0$ for $a\ne0$. Let $1\le m\le M-1$. Then $|\hat f(0)|=m/M\le1$. For $a\ne0$ choose the representative with $1\le|a|\le M/2$; then $\hat f(a)=\frac1M\omega^{-ac}\sum_{h=0}^{m-1}\omega^{-ah}$, and $\omega^{-ac}$ has modulus $1$, so, summing the geometric series,
\[
|\hat f(a)|=\frac1M\Big|\sum_{h=0}^{m-1}\omega^{-ah}\Big|=\frac{|\sin(\pi am/M)|}{M\,|\sin(\pi a/M)|}\le\frac{1}{M\sin(\pi|a|/M)}\le\frac1{2|a|},
\]
by $\sin(\pi y)\ge2y$ for $0\le y\le\frac12$. Each value $|a|=h\in\{1,\dots,\lfloor M/2\rfloor\}$ occurs for at most two residues, so $\sum_{a\ne0}|\hat f(a)|\le\sum_{h=1}^{\lfloor M/2\rfloor}\frac1h\le1+\ln(M/2)$, and the total is at most $2+\ln(M/2)<2+\ln M$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:H}(b)]
Let $L,\dots,L+M-1$ be the $M$ consecutive integers containing all values $c_t(\sigma)=\ip{U_t}{P_\sigma}$. Reduction modulo $M$ maps this window bijectively onto $\Z_M$, and it maps the window elements that are $\ge\theta_t$ (a final segment of the window, possibly empty or the whole window) onto a cyclic interval $I_t$. With $f_t=1_{I_t}$ we get $[c_t(\sigma)\ge\theta_t]=f_t(c_t(\sigma)\bmod M)=\sum_{a\in\Z_M}\hat f_t(a)\,\omega^{a\,c_t(\sigma)}$, where $a$ is any integer representative. Multiplying over $t$,
\[
1_C(\sigma)=\sum_{(a_1,\dots,a_q)\in\Z_M^q}\Big(\prod_{t=1}^q\hat f_t(a_t)\Big)\,\omega^{\ip{A_a}{P_\sigma}},\qquad A_a=\sum_{t=1}^qa_tU_t\in\Z^{d\times d}.
\]
Multiply by $\sgn(\sigma)$ and sum over $\sigma$. For each $a$, part~(a) applied to $W=(2\pi/M)A_a$ shows that $\sum_\sigma\sgn(\sigma)\omega^{\ip{A_a}{P_\sigma}}$ has modulus at most $d^{d/2}$, so $|\sum_{\sigma\in C}\sgn(\sigma)|\le\prod_t\sum_a|\hat f_t(a)|\cdot d^{d/2}\le(2+\ln M)^qd^{d/2}$ by Lemma~\ref{lem:fourier}.
\end{proof}

\section{Proof of the main theorem and its corollary}

We use two published lemmas. For disjoint nonempty sets $A,B\subseteq\{0,1\}^N$ let $\Pr_A$ and $\Pr_B$ denote the uniform distributions on $A$ and on $B$.

\begin{lemma}[Discriminator lemma {\cite[Lemma~3.3]{HMPST}}]\label{lem:disc}
Let $C_1,\dots,C_m:\{0,1\}^N\to\{0,1\}$ be arbitrary functions (not necessarily distinct), let $\alpha_1,\dots,\alpha_m$ and $k$ be integers, $\alpha=\sum_i|\alpha_i|$, and let $A,B\subseteq\{0,1\}^N$ be disjoint nonempty sets such that $[\sum_i\alpha_iC_i(x)\ge k]$ is $1$ on $A$ and $0$ on $B$. Then some $i$ has $|\Pr_A(C_i(x)=1)-\Pr_B(C_i(x)=1)|\ge1/\alpha$.
\end{lemma}

\begin{lemma}[Integer weights {\cite[Thm.~3.2 and its proof in Sect.~3]{Has94}}]\label{lem:int}
Every threshold function $F:\{-1,1\}^N\to\{-1,1\}$ can be written as $F(y)=\operatorname{sign}(a_0+\sum_{i=1}^Na_iy_i)$ with integers $a_0,\dots,a_N$ satisfying $|a_i|\le2^{-N}(N+1)^{(N+1)/2}$ for $1\le i\le N$, where the linear form does not vanish on $\{-1,1\}^N$. Consequently every threshold gate $[\ip wx\ge\theta]$ on $\{0,1\}^N$ equals $[\ip ux\ge t]$ on $\{0,1\}^N$ for an integer vector $u$ with $|u_i|\le(N+1)^{(N+1)/2}$ and an integer $t$.
\end{lemma}

The weight bound is H\aa stad's Theorem~3.2; that the form does not vanish on the cube is part of his proof in Section~3, which constructs it with $|a_0+\sum_ia_iy_i|\ge1$ there. The consequence follows by the substitution $y=2x-1$: the gate is a threshold function of $y$, and $a_0+\sum_ia_i(2x_i-1)=\ip{2a}x+a_0-\sum_ia_i$, so the gate equals $[\ip{2a}x\ge\sum_ia_i-a_0+1]$, and $|2a_i|\le2^{1-N}(N+1)^{(N+1)/2}\le(N+1)^{(N+1)/2}$.

The proofs of Theorems~\ref{thm:main} and~\ref{thm:dir} apply Lemma~\ref{lem:int} with $N=d^2$; the resulting integer weights have absolute value at most $B_d$ below, so every value $\ip U{P_\sigma}$ lies in the $M_d$ consecutive integers $-dB_d,\dots,dB_d$, and Lemma~\ref{lem:H}(b) is applied with $M=M_d$. Lemma~\ref{lem:const} bounds the factor $2+\ln M_d$ that this produces.

\begin{lemma}\label{lem:const}
Let $B_d=\lfloor(d^2+1)^{(d^2+1)/2}\rfloor$ and $M_d=2dB_d+1$, both integers. For every integer $d\ge4$, $2+\ln M_d\le d^{5/2}$.
\end{lemma}

\begin{proof}
From $M_d\le3dB_d$, $B_d\le(d^2+1)^{(d^2+1)/2}$ and $\ln(d^2+1)\le2\ln d+d^{-2}$ we get
\[
\ln M_d\le\ln3+\ln d+\tfrac{d^2+1}2\ln(d^2+1)\le\ln3+\ln d+\tfrac{d^2+1}2\big(2\ln d+d^{-2}\big)=\ln3+(d^2+2)\ln d+\tfrac{d^2+1}{2d^2},
\]
and with $(d^2+1)/(2d^2)\le17/32$ this gives $2+\ln M_d\le(d^2+2)\ln d+2+\ln3+\frac{17}{32}<(d^2+2)\ln d+3.64$. Since $\ln y\le\frac2e\sqrt y$ for $y>0$, we have $\ln d\le\frac2e d^{1/2}$, so $(d^2+2)\ln d\le\frac2e(d^{5/2}+2d^{1/2})$ and the bound is at most $\frac2e(d^{5/2}+2d^{1/2})+3.64$, and $(1-\frac2e)d^{5/2}\ge\frac4ed^{1/2}+3.64$ holds at $d=4$ (there the left side exceeds $8.45$ and the right side is below $6.59$), and the left side minus the right side is increasing for $d\ge2$, since its derivative $\frac52(1-\frac2e)d^{3/2}-\frac2ed^{-1/2}$ is positive there; so it holds for every $d\ge4$.
\end{proof}

The proof of Theorem~\ref{thm:main} rests on inequality~\eqref{eq:halfspace} below, the correlation bound of the abstract, which holds for every $d\ge2$ and every threshold gate $g$ on $\{0,1\}^{d\times d}$ with arbitrary real weights.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First, for every threshold gate $g$ on $\{0,1\}^{d\times d}$ and $H=\{\sigma\in S_d:g(P_\sigma)=1\}$,
\begin{equation}\label{eq:halfspace}
\Big|\sum_{\sigma\in H}\sgn(\sigma)\Big|\;\le\;d^{(d+5)/2}.
\end{equation}
For $d\in\{2,3\}$ this holds because the left side is at most $d!/2$. For $d\ge4$, Lemma~\ref{lem:int} with $N=d^2$ writes $g=[\ip Ux\ge t]$ with an integer matrix $U$ whose entries have absolute value at most $(d^2+1)^{(d^2+1)/2}$, hence at most $B_d$ since they are integers; then every value $\ip U{P_\sigma}=\sum_jU_{j\sigma(j)}$ lies in $\{-dB_d,\dots,dB_d\}$, a set of $M_d$ consecutive integers, and Lemma~\ref{lem:H}(b) with $q=1$ and Lemma~\ref{lem:const} give $|\sum_{\sigma\in H}\sgn(\sigma)|\le(2+\ln M_d)\,d^{d/2}\le d^{(d+5)/2}$.

Now take a circuit as in the theorem. Since $\sum_\ell v_\ell g_\ell(x)$ is an integer, the output is $[\sum_\ell v_\ell g_\ell(x)\ge\lceil\tau\rceil]$. Apply Lemma~\ref{lem:disc} with $C_\ell=g_\ell$, $A=\{P_\sigma:\sigma\text{ odd}\}$ and $B=\{P_\sigma:\sigma\text{ even}\}$, which have $d!/2$ elements each since $d\ge2$. Some gate $g=g_\ell$ has $|\Pr_A(g=1)-\Pr_B(g=1)|\ge1/\sum_\ell|v_\ell|$. With $H=\{\sigma:g(P_\sigma)=1\}$,
\[
\Pr_A(g=1)-\Pr_B(g=1)=\frac2{d!}\big(|\{\sigma\in H:\sigma\text{ odd}\}|-|\{\sigma\in H:\sigma\text{ even}\}|\big)=-\frac2{d!}\sum_{\sigma\in H}\sgn(\sigma),
\]
so $|\sum_{\sigma\in H}\sgn(\sigma)|\ge d!/(2\sum_\ell|v_\ell|)$, and~\eqref{eq:halfspace} gives $\sum_\ell|v_\ell|\ge d!/(2d^{(d+5)/2})$. For a majority vote all $v_\ell=1$ and $\sum_\ell|v_\ell|=s$. Finally $\log_2d!=d\log_2d-O(d)$, so $\log_2(d!/(2d^{(d+5)/2}))=\frac d2\log_2d-O(d)$, and $d=\sqrt{n'}$.
\end{proof}

Repeated gates are allowed, since the functions $C_\ell$ in Lemma~\ref{lem:disc} need not be distinct.

\begin{proof}[Proof of Corollary~\ref{cor:total}]
Substitute $u_k=\sigma(k)-1$ for $\sigma\in S_d$, which fits in $b\ge\lceil\log_2d\rceil$ bits. Bit $p$ of $u_k$ equals $\sum_{h=1}^d\mathrm{bit}_p(h-1)\,(P_\sigma)_{kh}$, a linear function of $P_\sigma$; so each gate $g_\ell$, composed with this substitution, is a threshold gate on $P_\sigma$ with real weights, and the top gate is unchanged. The pairs $j<k$ with $u_j>u_k$ are the inversions of $\sigma$, so the composed circuit computes the sign of $\sigma$, and Theorem~\ref{thm:main} gives the bound. For $b=\lceil\log_2d\rceil$ we have $n=d\log_2d+O(d)$ and $\log_2(d!/(2d^{(d+5)/2}))=\frac d2\log_2d-O(d)=(\frac12-o(1))n$.
\end{proof}

\begin{remark}[Sharpness of~\eqref{eq:halfspace}]\label{rem:sharp}
Up to a factor polynomial in $d$, \eqref{eq:halfspace} cannot be improved. The proof above gives $\sum_\ell|v_\ell|\ge d!/(2\max_H|\sum_{\sigma\in H}\sgn(\sigma)|)$, with the maximum over halfspaces $H$; so with the uniform distributions on even and on odd permutations it cannot give more than $\sum_\ell|v_\ell|\ge\pi(d-1)\,d!/d^{d/2}$, which exceeds the bound of Theorem~\ref{thm:main} by the factor $2\pi(d-1)d^{5/2}$. Index rows and columns by $0,\dots,d-1$, let $W_{jk}=(jk\bmod d)$, $D=d(d-1)$, and $T_m=\sum_{\sigma:\,\ip W{P_\sigma}>m}\sgn(\sigma)$ for $-1\le m\le D$. Then some $m$ has $|T_m|\ge d^{d/2}/(2\pi(d-1))$. Each set $\{\sigma:\ip W{P_\sigma}>m\}$ is a halfspace $H$ with signed count $T_m$, so $\max_H|\sum_{\sigma\in H}\sgn(\sigma)|\ge d^{d/2}/(2\pi(d-1))$, and the bound $d!/(2\max_H|\sum_{\sigma\in H}\sgn(\sigma)|)$ of the proof is at most $\pi(d-1)\,d!/d^{d/2}$. Indeed, the polynomial $f(t)=\sum_\sigma\sgn(\sigma)t^{\ip W{P_\sigma}}$ equals $\det[t^{W_{jk}}]$ by the Leibniz formula; $f(1)=0$ because the all-ones matrix is singular, and $|f(e^{2\pi i/d})|=d^{d/2}$ because $[e^{2\pi ijk/d}]$ has orthogonal rows of norm $\sqrt d$. Since all exponents lie in $\{0,\dots,D\}$ and $T_{-1}=f(1)=0=T_D$, summation by parts (the coefficient of $t^e$ in $f$ is $T_{e-1}-T_e$) gives $f(t)=(t-1)\sum_{m=0}^{D-1}T_mt^m$, so, with $|e^{2\pi i/d}-1|=2\sin(\pi/d)\le2\pi/d$, $d^{d/2}\le|e^{2\pi i/d}-1|\cdot D\max_m|T_m|\le\frac{2\pi}d\,d(d-1)\max_m|T_m|$.
\end{remark}

\section{Bottom gates with few weight directions}\label{sec:dir}

Two weight vectors $w,w'\in\R^{d\times d}$ have the same \emph{direction} if $w'=\lambda w$ for a real $\lambda\ne0$ (so $w$ and $-w$ have the same direction). On permutation matrices, a gate whose weight vector is $\lambda u$ depends on $\sigma$ only through the number $\ip u{P_\sigma}$. So a circuit whose bottom weight vectors have $r$ directions $u_1,\dots,u_r$ sees $\sigma$ only through the $r$ numbers $\ip{u_1}{P_\sigma},\dots,\ip{u_r}{P_\sigma}$, each compared with thresholds. Theorem~\ref{thm:dir} shows that such a circuit needs a number of gates super-polynomial in $d$ to compute the sign of a permutation when $r=o(d)$, even with an arbitrary top function.

\begin{theorem}\label{thm:dir}
Let $d\ge4$ and $r\ge1$ be integers, let $g_1,\dots,g_s$ be threshold gates on $\{0,1\}^{d\times d}$ with arbitrary real weights whose weight vectors have at most $r$ directions, and let $F:\{0,1\}^s\to\{0,1\}$ be an arbitrary function. If $F(g_1(P_\sigma),\dots,g_s(P_\sigma))=1$ exactly when $\sigma\in S_d$ is odd, then
\[
s+1\;\ge\;d^{\,(1-2/\ln d)\,d/(2r)\,-\,5}.
\]
\end{theorem}

The exponent is positive exactly when $r<(1-2/\ln d)\,d/10$, and the bound is super-polynomial in $d$ (and in the number $n'=d^2$ of input bits) whenever $r=o(d)$. Theorem~\ref{thm:dir} does not follow from Theorem~\ref{thm:main}, because its top function is arbitrary. A wire from an input $x_{jk}$ to the top counts as the gate $[x_{jk}\ge1]$ with its own direction. On the Boolean cube the analog fails: the parity of $x\in\{0,1\}^N$ equals $[\sum_{t=1}^N(-1)^{t+1}[\sum_jx_j\ge t]\ge1]$, whose $N$ bottom gates have one direction.

\begin{proof}
Let the weight vectors fall into $r'\le r$ direction classes with representatives $u_1,\dots,u_{r'}$ and $s_k$ gates in class $k$. Fix $k$ and let $\gamma_1<\dots<\gamma_p$ be the values $\ip{u_k}{P_\sigma}$, $\sigma\in S_d$. A gate of class $k$ has weight vector $\lambda u_k$ with $\lambda\ne0$, so on permutation matrices it is the indicator of $\{\ip{u_k}{P_\sigma}\ge\theta/\lambda\}$ or of $\{\ip{u_k}{P_\sigma}\le\theta/\lambda\}$; as a function of the value it is $1$ exactly on $\{\gamma_1,\dots,\gamma_h\}$ or exactly on $\{\gamma_{h+1},\dots,\gamma_p\}$ for some cut position $h\in\{0,\dots,p\}$. The $s_k$ cut positions split $\gamma_1,\dots,\gamma_p$ into at most $s_k+1$ runs of consecutive values on each of which every gate of class $k$ is constant. Choosing one run $[\alpha_k,\beta_k]$ for each class gives a partition of $S_d$ into at most $\prod_k(s_k+1)\le(s+1)^r$ sets
\[
X=\{\sigma:\ip{u_k}{P_\sigma}\ge\alpha_k\text{ and }\ip{-u_k}{P_\sigma}\ge-\beta_k\text{ for }k=1,\dots,r'\},
\]
on each of which all gates, and hence the output, are constant. So each $X$ consists of permutations of one parity, and $|X|=|\sum_{\sigma\in X}\sgn(\sigma)|$. By Lemma~\ref{lem:int} each of the $2r'$ halfspaces defining $X$ is $\{\sigma:\ip U{P_\sigma}\ge t\}$ for an integer matrix $U$ with integer entries of absolute value at most $B_d$, whose values on permutation matrices lie in the $M_d$ consecutive integers $-dB_d,\dots,dB_d$. Lemma~\ref{lem:H}(b) with $q=2r'$ and Lemma~\ref{lem:const} give $|X|\le(2+\ln M_d)^{2r'}d^{d/2}\le d^{5r+d/2}$. Summing over the sets $X$, $d!\le(s+1)^rd^{5r+d/2}$. With $\ln d!\ge d\ln d-d$ this gives $r\ln(s+1)\ge\frac d2(\ln d-2)-5r\ln d$, and dividing by $r\ln d$ gives the claim.
\end{proof}

\section*{AI use statement}

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models through Claude Code. Claude Opus 5.5 found Lemma~\ref{lem:H}, Theorems~\ref{thm:main} and~\ref{thm:dir} and Corollary~\ref{cor:total}, and drafted this text. Separate Claude Opus 5.5 instances re-derived Lemma~\ref{lem:H}, Corollary~\ref{cor:total}, Theorem~\ref{thm:dir} and the example of Remark~\ref{rem:sharp}. A further separate Claude Opus 5.5 instance read the final note as a referee, re-derived Theorem~\ref{thm:main} and recomputed every printed number, and its corrections were applied. These agent checks are not peer review.

\end{document}